\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,microtype,enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Counting vanishing second-derivative subspaces of cubic bent functions},pdfauthor={John Tripodo},pdfsubject={Exact counting complexity and Boolean bent-function geometry}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\M}{\mathcal M}

\newcommand{\gq}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!2}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\shP}{\#\mathrm P}

\title{Counting vanishing second-derivative subspaces\protect\\ of cubic bent functions}
\author{John Tripodo}
\date{21 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a Boolean function on $2n$ variables, an $\M$-subspace is a linear subspace whose pairs of directions have identically zero second derivative at every ambient point. We study the exact number of its $n$-dimensional $\M$-subspaces when the function is given by an explicit algebraic normal form. Counting is polynomial-time computable at degree at most two, whereas at degree at most three it is $\shP$-complete under polynomial-time metric reductions. Hardness holds on explicitly constructed bent functions of exact degree three in the identity-permutation Maiorana--McFarland class, and a single counting answer suffices. Lean verifies the graph-to-count identity and the accepted-certificate bijection; the bit-complexity arguments remain written.

The proof separates two geometric questions that cannot be conflated. We first count every $\M$-subspace of $f(x)+x\cdot y$ by the subspaces of $f$ on which second derivatives are constant, obtaining an invertible all-grade transform. We then classify the top-dimensional constant-derivative subspaces of a guarded cubic form. Their count is an independence-polynomial evaluation of a graph determined by the cubic monomials. Padding and exact integer decoding turn this geometric encoding into the one-answer reduction. The grade in the hardness theorem is half the ambient dimension and grows with the input; the result is neither a fixed-numerical-grade statement nor an approximation-hardness theorem.
\end{abstract}

\section{Introduction}
The geometry of second derivatives provides a useful way to organize Boolean bent functions. A linear subspace $U$ is an $\M$-subspace of $F$ if
\[
 D_uD_vF(z)=0\qquad(u,v\in U,\ z\text{ arbitrary}).
\]
Such subspaces are central to the description of the Maiorana--McFarland class and its equivalence invariants. Their number is a geometric invariant, but an invariant need not be efficiently evaluable from a short description of the function.

This paper addresses that distinction at the first nonquadratic degree. We give a complete exact-counting complexity transition between degrees two and three. The hard functions are not obtained by making bentness difficult to recognize: every hard instance has the explicit form
\[
 H(x,y)=f(x)+x\cdot y,
\]
whose Walsh spectrum is immediate. Nor does the reduction ask whether a suitable subspace exists. These functions always have the canonical half-dimensional $y$-subspace. The difficulty is counting \emph{all} half-dimensional subspaces, including those not aligned with the displayed splitting.

The main structural ingredient is an exact accounting of these nonaligned spaces. Projection onto the $x$-coordinates sends them to \emph{relaxed} $\M$-subspaces of $f$, where every second derivative is constant but need not be zero. Each relaxed space has a precisely computable number of lifts. This distinction matters: a quadratic modification of $f$ changes its ordinary derivative constraints but does not change its relaxed-space collection, and a linear shear removes that modification after completion.

To retain graph information, we therefore encode it in a cubic symbol. Three-dimensional guard blocks force the \emph{top-dimensional} relaxed spaces to be products of lines. Four of the seven lines in each block are active, and three are inactive. The permitted active sets are independent sets of a graph. This yields a weighted independence polynomial with an explicit correction for an auxiliary block. Finally, unused variables turn the relaxed spectrum into an integer polynomial evaluated at a large power of two. One exact count determines its highest coefficient; a second, modular decoding step determines the independent-set count of the input graph.

The reduction at a glance:
\[
\begin{gathered}
\text{graph}
\longrightarrow \text{false-twin graph}
\longrightarrow \text{guarded cubic}
\longrightarrow \text{padding}
\longrightarrow \text{bent completion}
\\[2pt]
\longrightarrow \text{one half-dimensional count}
\longrightarrow \text{top radix digit}
\longrightarrow \text{independent-set count}.
\end{gathered}
\]

\subsection{Main statement and its scope}
An input to $\mathsf C_d$ consists of an explicit list of $2n$ coordinates and a Boolean algebraic normal form (ANF) of degree at most $d$. Its value is the number of distinct $n$-dimensional $\M$-subspaces. Invalid encodings return zero. Repeated monomials are canceled over $\F$ before the degree check. The coordinate list is explicit, so the ambient dimension cannot be exponentially larger than the input length. For $n=0$, the unique zero-space is counted once.

A polynomial-time \emph{metric reduction} from a counting function $g$ to $h$ consists of polynomial-time maps $\sigma$ and $\tau$ such that
\[
 g(x)=\tau\bigl(x,h(\sigma(x))\bigr).
\]
Thus one exact answer is allowed, followed by postprocessing that may use the original input. This is not necessarily a parsimonious reduction.

\begin{theorem}[Degree-two/degree-three counting transition]\label{thm:main}
\textit{Status: written proof (for Lean-checked finite components, see Appendix~\ref{app:formal}).} The function $\mathsf C_2$ belongs to $\FP$. The function $\mathsf C_3$ is $\shP$-complete under polynomial-time metric reductions. Its hardness holds on explicitly constructed Walsh-bent functions of exact algebraic degree three in the identity-permutation Maiorana--McFarland class.
\end{theorem}
The theorem is an unconditional classification under the stated reductions, not a proof that $\FP\ne\shP$. The counted grade is always half the ambient dimension and is not a fixed numerical constant. We do not count all inclusion-maximal subspaces of varying dimensions. No assertion about approximate counting, arbitrary bent-function recognition, or functions outside the Maiorana--McFarland class is needed.

\subsection{Relation to earlier work}
Polujan and Pott introduced relaxed $\M$-subspaces and used them to study direct sums and membership in the completed Maiorana--McFarland class~\cite{PolujanPott}. Pasalic, Polujan, Kudin and Zhang systematically studied the origin and number of $\M$-subspaces of Maiorana--McFarland functions, including conditions for uniqueness of the canonical half-dimensional subspace~\cite{PasalicEtAl}. The 2026 survey of Pasalic, Polujan, Zhang and Kudin records these objects, their equivalence invariance, and the classical quadratic count~\cite[Section~5.1]{Survey2026}. We use these established objects and the classical bent construction; we do not claim a new definition of relaxed subspaces or a new construction outside that class.

There is also a classical connection with alternating forms. For a cubic $f$, its third derivative is an alternating trilinear form $T_f$, and a relaxed $\M$-subspace $U$ satisfies $T_f(U,U,V)=0$. Thus it is a $2$-singular subspace in the terminology of Draisma and Shaw~\cite{DraismaShaw}, who also study constructions from families of alternating bilinear forms. Bei, Chen, Guan, Qiao and Sun prove that maximum independent set reduces to maximum common-isotropic dimension for alternating matrix spaces~\cite{BeiEtAl}. Qiao's polynomial counts common-isotropic subspaces over finite fields and specializes at $q=1$ to the graph's independent-set counts~\cite[Theorem~1.2]{QiaoIsotropic}. In particular, if the field size may vary, polynomial interpolation reduces independent-set counting to common-isotropic subspace counting with multiple oracle queries. Pak uses related interpolation in an abelian-subgroup counting reduction~\cite[Section~7.1]{PakCounting}. Neither the graph--isotropic correspondence nor the use of isotropic enumeration to recover independent-set counts is a contribution of this paper. Here the field stays $\F$, the query is an explicit cubic bent function, and one exact count of its ordinary half-dimensional $\M$-subspaces suffices.

The computational starting point is exact independent-set counting. Briquel and Koiran prove its $\shP$-completeness under a one-answer many-one counting convention~\cite[Definition~2 and Theorem~7(2)]{BriquelKoiran}; that convention is contained in the metric convention used here. Independence polynomials, false-twin substitution, Gaussian coefficients, symplectic subspace counts, and radix or modular extraction are standard tools. The contribution considered here is their explicit geometric composition: the full completion fibers, the guarded-cubic top-space classification, and the resulting one-answer hardness theorem for ordinary half-dimensional $\M$-spaces of cubic bent functions.

\section{Definitions and elementary derivative facts}\label{sec:prelim}
For $f:\F^m\to\F$ and $u\in\F^m$, write
\[
 D_uf(z)=f(z+u)+f(z).
\]
All values and polynomial coefficients in derivative identities are in $\F$. The ANF is the unique squarefree polynomial representing $f$.

\begin{definition}
A linear subspace $A\le\F^m$ is an ordinary $\M$-subspace if $D_uD_vf$ is the zero function for all $u,v\in A$. It is a relaxed $\M$-subspace if each $D_uD_vf$ is a constant function. Write $N_t(f)$ and $R_t(f)$ for the respective numbers of $t$-dimensional subspaces.
\end{definition}
Both conditions quantify over every ambient basepoint, not merely over points of $A$. Zero- and one-dimensional subspaces satisfy both conditions, since $D_u^2=0$.

Let $T_uf(z)=f(z+u)$. The identities
\begin{equation}\label{eq:diffadd}
 D_{u+v}=D_u+T_uD_v,\qquad D_uD_v=D_vD_u
\end{equation}
show that checking vanishing second derivatives on all pairs of basis vectors is sufficient for an ordinary $\M$-subspace. They similarly extend constant second derivatives from basis pairs to the whole subspace. On a relaxed subspace $A$, the function
\[
 C_A(u,v)=D_uD_vf(z)
\]
is independent of $z$ and is an alternating bilinear form on $A$. Indeed symmetry and $C_A(u,u)=0$ are immediate, and~\eqref{eq:diffadd} gives additivity because translations leave constants unchanged.

We use $\gq{m}{j}$ for the number of $j$-spaces in $\F^m$, with value zero for invalid indices. Counting ordered independent bases gives
\begin{equation}\label{eq:gaussian}
 \gq{m}{j}=\prod_{i=0}^{j-1}\frac{2^m-2^i}{2^j-2^i}.
\end{equation}
All counts appearing below have $O(m^2)$ bits when the ambient dimension is $O(m)$.

\section{Every subspace of a bent completion}\label{sec:completion}
For an arbitrary Boolean function $f:\F^m\to\F$, define
\[
 H_f(x,y)=f(x)+x\cdot y\qquad(x,y\in\F^m).
\]
At frequency $(s,t)$ its Walsh transform is
\begin{equation}\label{eq:walsh}
 \sum_{x,y}(-1)^{f(x)+x\cdot y+s\cdot x+t\cdot y}
 =2^m(-1)^{f(t)+s\cdot t}.
\end{equation}
Thus $H_f$ is bent for every $f$. The proof is just the inner sum over $y$, which vanishes unless $x=t$.

\begin{theorem}[Completion spectrum]\label{thm:transform}
For $0\le t\le m$,
\begin{equation}\label{eq:transform}
 N_t(H_f)=\sum_{a=0}^{t} R_a(f)\,
 \gq{m-a}{t-a}\,
 2^{a(m-t+a)-\binom a2}.
\end{equation}
There are no $\M$-subspaces of $H_f$ of dimension greater than $m$. The transform is triangular and invertible over the rational numbers; its diagonal coefficient at grade $t$ is $2^{tm-\binom t2}$.
\end{theorem}
\begin{proof}
Let $U\le X\oplus Y$ be an ordinary $\M$-subspace of dimension $t$. Put
\[
 A=\operatorname{proj}_XU,\quad a=\dim A,\quad
 K=U\cap Y,\quad k=\dim K=t-a.
\]
Literal differentiation gives
\begin{equation}\label{eq:completion-derivative}
 D_{(u,b)}D_{(v,d)}H_f(x,y)
 =D_uD_vf(x)+u\cdot d+v\cdot b.
\end{equation}
It follows that $A$ is relaxed and $K\le A^\perp$. In particular $k\le m-a$, so $t\le m$.

Conversely, fix a relaxed $a$-space $A$ and a $k$-space $K\le A^\perp$. Every subspace with this projection and kernel is uniquely specified by a linear map
\[
 L:A\longrightarrow Y/K,
 \qquad U=\{(u,y):u\in A,\ y+K=L(u)\}.
\]
The pairing induces a surjection $Y/K\to A^*$ with kernel of dimension $m-k-a$. The condition that~\eqref{eq:completion-derivative} vanish is
\begin{equation}\label{eq:section}
 u\cdot L(v)+v\cdot L(u)=C_A(u,v).
\end{equation}
In a basis of $A$, the evaluation matrix of $L$ is an arbitrary $a\times a$ matrix. Equation~\eqref{eq:section} imposes exactly $\binom a2$ independent off-diagonal pair-sum conditions; its diagonal remains free. Every alternating right-hand side occurs. The kernel of $Y/K\to A^*$ contributes a further $a(m-k-a)$ free parameters. Hence there are
\[
 2^{a(m-k)-\binom a2}
\]
valid maps for each $K$. There are $\gq{m-a}{k}$ choices of $K$, and every $U$ has a unique projection, kernel, and quotient map. Summing these disjoint fibers proves~\eqref{eq:transform}. At $a=t$, the Gaussian factor is one, giving the stated nonzero diagonal.
\end{proof}

\begin{corollary}[Recovering the relaxed spectrum]\label{cor:invert}
For $0\le d\le m$, the values $N_0(H_f),\ldots,N_d(H_f)$ determine $R_0(f),\ldots,R_d(f)$ by triangular substitution in polynomial bit complexity.
\end{corollary}
\begin{proof}
The coefficient array is explicitly computable using~\eqref{eq:gaussian}. At grade $t$, subtract the already known terms with $a<t$ and divide by the nonzero diagonal. Divisions are exact for genuine counting data. There are polynomially many operations on $O(m^2)$-bit integers and their exact rational intermediates.
\end{proof}

\subsection{Why a quadratic graph interaction is insufficient}
If $q(x)$ has degree at most two, then every $D_uD_vq$ is constant, and therefore
\[
 R_a(f+q)=R_a(f)\qquad\text{for every }a.
\]
Theorem~\ref{thm:transform} already implies equal completion spectra. More directly, for the homogeneous quadratic part write that part as $q_2$ and choose a linear map $L$ with $x\cdot Lx=q_2(x)$. The invertible shear $(x,y)\mapsto(x,y+Lx)$ removes that part from the completion; affine parts do not affect second derivatives. Thus a graph count encoded only by quadratic corrections may disappear completely after bent completion. The cubic encoding below is designed to avoid this obstruction.

\section{Top-dimensional spaces of guarded cubics}\label{sec:geometry}
Take $g$ three-dimensional blocks with coordinates $(x_i,y_i,z_i)$ and let $\gamma(x_1,\ldots,x_g)$ be any squarefree homogeneous cubic. Define
\begin{equation}\label{eq:guarded}
 f_\gamma(x,y,z)=\sum_{i=1}^g x_iy_iz_i+\gamma(x).
\end{equation}
Let $S_\gamma$ be the simple graph on $\{1,\ldots,g\}$ whose edge $ij$ is present exactly when some monomial of $\gamma$ contains both $x_i$ and $x_j$. Write
\[
 I_G(z)=\sum_{S\text{ independent in }G}z^{|S|}
\]
for the independence polynomial.

\begin{theorem}[Guarded-cubic top geometry]\label{thm:geometry}
Every relaxed $\M$-subspace of $f_\gamma$ has dimension at most $g$. A relaxed subspace of dimension $g$ is uniquely a direct sum of one nonzero line in each three-dimensional block. Its active indices, where that line has nonzero $x_i$-coordinate, form an independent set of $S_\gamma$. Conversely every such choice gives a relaxed $g$-space. Consequently
\begin{equation}\label{eq:top-count}
 R_g(f_\gamma)=3^g I_{S_\gamma}(4/3),\qquad R_j(f_\gamma)=0\ (j>g).
\end{equation}
\end{theorem}
\begin{proof}
The cubic symbol of $f_\gamma$ is the alternating trilinear form
\[
 \alpha=\sum_i x_i\wedge y_i\wedge z_i+\gamma.
\]
For a cubic Boolean function, a second derivative is affine, and its linear part is the contraction $w\mapsto\alpha(u,v,w)$. Thus a subspace is relaxed exactly when all these contractions vanish.

Write the ambient space as $X\oplus Y$, with $X=\F^g$ and $Y=\bigoplus_iY_i$, $\dim Y_i=2$. Let $\omega_i$ be the nondegenerate alternating form on $Y_i$. For $a=(l,w)$, $a'=(l',w')$, and a test vector $(h,v)$,
\begin{align}\label{eq:contraction}
 \alpha(a,a',(h,v))
 &=\sum_i\bigl[h_i\omega_i(w_i,w'_i)
   +l_i\omega_i(w'_i,v_i)+l'_i\omega_i(w_i,v_i)\bigr]
   +\gamma(l,l',h).
\end{align}
The $Y$-test coefficients and the $X$-test coefficients are separate.

For a relaxed space $A$, let $L$ be its projection onto $X$, $K=A\cap Y$, and $S$ the coordinate support of $L$. Applying~\eqref{eq:contraction} to two vectors of $K$ shows that the projection of $K$ onto each $Y_i$ is isotropic, hence has dimension at most one. Pairing a vector of $K$ with a vector of $A$ whose $i$th $X$-coordinate is one shows, from the $Y_i$-test coefficient, that the projection of $K$ onto $Y_i$ is zero whenever $i\in S$. Therefore
\begin{equation}\label{eq:dimension-bound}
 \dim A=\dim L+\dim K\le\dim L+g-|S|\le g.
\end{equation}

Suppose equality holds. Then $L=\F^S$ and
\[
 K=\bigoplus_{j\notin S}\ell_j
\]
for nonzero lines $\ell_j\le Y_j$. For each $i\in S$ choose a lift $a_i\in A$ of the coordinate vector $e_i$. Pair $a_i$ with a generator of $\ell_j$ for $j\notin S$. The $X_j$-test coefficient forces the $Y_j$-component of $a_i$ to lie in $\ell_j$. Subtracting an element of $K$ removes all inactive components.

For distinct active indices $i,j$, the $Y_i$-test coefficient of $\alpha(a_i,a_j,\cdot)$ now forces the $Y_i$-component of $a_j$ to vanish. Thus each normalized active lift is supported entirely on its own block. This argument also covers zero or one active index, when the corresponding pair conditions are empty.

The block-volume terms have zero contraction on two different block lines. The remaining conditions are
\[
 \gamma(e_i,e_j,h)=0\qquad(i,j\in S,\ i\ne j,\ h\in X),
\]
which hold exactly when $S$ is independent in $S_\gamma$: different remaining coordinates give distinct coefficients of each squarefree cubic monomial. The converse follows from the same formula and trilinearity. There are four active lines $(1,y,z)$ and three inactive nonzero lines $(0,y,z)$ in each block. Summing $4^{|S|}3^{g-|S|}$ over independent $S$ proves~\eqref{eq:top-count}.
\end{proof}

\begin{remark}[The maximal-dimension hypothesis is essential]
The proof does not assert that lower-dimensional relaxed spaces are block products. Before equality in~\eqref{eq:dimension-bound}, $\gamma$ can cancel parts of the $X$-test coefficients of the block form. The separate $Y$-tests and the dimension equality are what justify the product classification.
\end{remark}

\subsection{An arbitrary graph and its auxiliary-block correction}
For a simple graph $G$ on $q$ explicitly represented vertices, add a block indexed by $0$ and set
\begin{equation}\label{eq:cone}
 f_G=\sum_{i=0}^{q}x_iy_iz_i+x_0\sum_{ij\in E(G)}x_ix_j.
\end{equation}
This polynomial has exact degree three on $d=3(q+1)$ variables, even when $G$ has no edges. Its shadow graph consists of $G$ plus an auxiliary vertex adjacent precisely to the nonisolated vertices of $G$. If $\iota(G)$ is the number of isolates, then
\[
 I_{S_\gamma}(z)=I_G(z)+z(1+z)^{\iota(G)}.
\]
Hence Theorem~\ref{thm:geometry} gives
\begin{equation}\label{eq:apex}
 R_{q+1}(f_G)=3^{q+1}I_G(4/3)
       +4\,3^{q-\iota(G)}7^{\iota(G)}.
\end{equation}
The second term must not be dropped. For an edgeless graph, the count is $7^{q+1}$, as it must be for $q+1$ independent guard blocks.

For a graph consisting of one edge and its two endpoints, the auxiliary vertex makes the shadow graph a triangle. The top relaxed-space count is $3^3+3\cdot4\cdot3^2=135$: either no block is active, or exactly one of the three is active. With the edge removed, all three blocks are independent and the count is $7^3=343$.

\section{Padding turns one count into a polynomial value}\label{sec:padding}
Let $f$ be defined on $\F^d$ and add $r$ unused source coordinates. Its bent completion is
\begin{equation}\label{eq:padded}
 H_{f,r}(u,s;v,t)=f(u)+u\cdot v+s\cdot t,
 \qquad u,v\in\F^d,\ s,t\in\F^r.
\end{equation}
Let
\[
 \Pi_r=\prod_{i=1}^r(1+2^i),\qquad \Pi_0=1.
\]

\begin{proposition}[Half-dimensional padding identity]\label{prop:padding}
For every nonnegative integer $r$,
\begin{equation}\label{eq:padding}
 N_{d+r}(H_{f,r})
 =\Pi_r\sum_{j=0}^{d}R_j(f)\,2^{j(j+1)/2}(2^r)^j.
\end{equation}
\end{proposition}
\begin{proof}
Let $f^{(r)}(u,s)=f(u)$. Projection of a relaxed $a$-space of $f^{(r)}$ onto the original coordinates has dimension $j$ and kernel dimension $\ell=a-j$ in the unused coordinates. For each relaxed projected space there are $\gq r\ell$ kernels and $2^{j(r-\ell)}$ quotient graph maps. Therefore
\[
 R_a(f^{(r)})=\sum_{j+\ell=a}R_j(f)\gq r\ell2^{j(r-\ell)}.
\]
At the half-dimensional grade, Theorem~\ref{thm:transform} contributes coefficient $2^{a(a+1)/2}$. Substituting and using
\[
 j(r-\ell)+(j+\ell)(j+\ell+1)/2
 =jr+j(j+1)/2+\ell(\ell+1)/2
\]
reduces the remaining sum to
\[
 \sum_{\ell=0}^r\gq r\ell2^{\ell(\ell+1)/2}
 =\prod_{i=1}^r(1+2^i)=\Pi_r.
\]
This is the finite Gaussian binomial identity. It also follows by induction from the Gaussian recurrence, or by expanding $\prod_{i=0}^{r-1}(1+2^iz)$ and setting $z=2$. Empty dimensions satisfy the same formulas.
\end{proof}

\begin{lemma}[One-answer extraction]\label{lem:extract}
Suppose $R_j(f)=0$ for $j>g$, where $g\le d$. Set
\[
 r=dg+\frac{g(g+1)}2+2,\qquad B=2^r.
\]
Given $T=N_{d+r}(H_{f,r})$, one can recover $R_g(f)$ by
\begin{equation}\label{eq:extract}
 P=T/\Pi_r,\qquad
 R_g(f)=\frac{\lfloor P/B^g\rfloor}{2^{g(g+1)/2}}.
\end{equation}
\end{lemma}
\begin{proof}
There are at most $2^{dj}$ ordered $j$-tuples in $\F^d$, hence at most that many $j$-subspaces. Thus every coefficient
\[
 c_j=R_j(f)2^{j(j+1)/2}\quad(0\le j\le g)
\]
is at most $2^{dg+g(g+1)/2}=B/4<B$. Proposition~\ref{prop:padding} states that $P=\sum_{j=0}^gc_jB^j$. The nonnegative lower coefficients occupy less than one unit in the top radix position, so $\lfloor P/B^g\rfloor=c_g$. The last division is exact.
\end{proof}
This deliberately simple padding choice is sufficient for polynomial-time hardness. It is not claimed optimal, and no bound on the full input bit length is inferred merely from the variable count.

\section{A single-query reduction from independent sets}\label{sec:reduction}
We now prove the hard part of Theorem~\ref{thm:main}. Given a graph $G$ on $h\ge1$ explicit vertices, replace each vertex by $h$ mutually nonadjacent false twins. Replace each original edge by the complete bipartite graph between its two clone clusters. Call the resulting graph $J$. It has
\[
 q=h^2,\qquad \iota(J)=h\,\iota(G).
\]
Let $g=q+1$, $d=3g$, and form the guarded cubic $f_J$ in~\eqref{eq:cone}. Apply Lemma~\ref{lem:extract} and make one $\mathsf C_3$ query on the explicit ANF of $H_{f_J,r}$. This is a bent polynomial of exact degree three by~\eqref{eq:walsh}, since the guard cubics cannot cancel with the quadratic pairings. The answer determines $R_g(f_J)$.

Write $\iota=\iota(G)$. Subtract the auxiliary-block correction and divide by three:
\begin{equation}\label{eq:W}
 W=\frac{R_g(f_J)-4\,3^{q-h\iota}7^{h\iota}}3
   =3^qI_J(4/3).
\end{equation}
The division by three accounts for the extra guard block; it is not optional.

The false-twin substitution identity is
\begin{equation}\label{eq:twins}
 I_J(z)=I_G\bigl((1+z)^h-1\bigr).
\end{equation}
Indeed, a selected original vertex corresponds to a nonempty subset of its clone cluster, whose combined weight is $(1+z)^h-1$. Let
\[
 I_G(z)=\sum_{k=0}^h i_kz^k,\qquad A=3^h,\qquad D=7^h-3^h.
\]
Equations~\eqref{eq:W} and~\eqref{eq:twins} give the integer identity
\begin{equation}\label{eq:modencode}
 W=\sum_{k=0}^h i_k A^{h-k}D^k.
\end{equation}
Here $\gcd(A,D)=1$ and $0\le i_k\le2^h<A$.

\begin{lemma}[Modular decoding]\label{lem:decode}
All coefficients $i_k$ in~\eqref{eq:modencode} can be recovered by exact integer arithmetic in polynomial time.
\end{lemma}
\begin{proof}
Initialize $V_h=W$. For $k=h,h-1,\ldots,0$, use
\begin{align*}
 i_k&=\bigl((V_k\bmod A)(D^k)^{-1}\bmod A\bigr),\\
 V_{k-1}&=(V_k-i_kD^k)/A\qquad(k\ge1).
\end{align*}
The inverse exists modulo $A$. Inductively,
\[
 V_k=\sum_{j=0}^k i_jA^{k-j}D^j.
\]
Reduction modulo $A$ isolates $i_kD^k$. The residue determines $i_k$ uniquely because $i_k<A$, and subtraction followed by division gives the next invariant. At the end $V_0=i_0$. Summing the recovered coefficients gives $I_G(1)$, the number of independent sets.
\end{proof}

\paragraph{Direct recovery of the total.}
There is a shorter route when only the number of independent sets is required.
For $h\ge 2$ put $M=D-A=7^h-2\cdot 3^h$. Then $M>2^h$.
Indeed, $2\cdot3^2+2^2<7^2$, and at each step the left side
of $2\cdot3^h+2^h<7^h$ grows by at most a factor of three.
Since $D\equiv A\pmod M$, equation~\eqref{eq:modencode} gives
\[
 W\equiv A^h\sum_{k=0}^h i_k\pmod M.
\]
Also $M\equiv1\pmod3$, so $u=(2M+1)/3$ is integral and $3u\equiv1\pmod M$.
Consequently
\[
 I_G(1)=\bigl(u^{h^2}W\bmod M\bigr).
\]
The least nonnegative residue is exact because $I_G(1)\le 2^h<M$.
Compute the power by modular exponentiation. For a single vertex the answer is two.

\subsection{Bit complexity and precise reduction convention}
The empty graph on no vertices is handled directly with answer one.
To implement the metric map even on this input, issue the fixed query
$H_f$ for $f(x)=x_1x_2x_3$ and ignore its answer. For $h\ge1$, we have $q,g,d=O(h^2)$, $r=O(h^4)$, and the query has $2(d+r)=O(h^4)$ variables. It has $O(h^4)$ ANF monomials: guard cubics, cloned-edge cubics, and identity pairings. Its explicit encoding length is $O(h^4\log(h+1))$ with ordinary binary coordinate indices.

The radix evaluation $P(2^r)$ has $O(rg)=O(h^6)$ bits. The factor $\Pi_r$ and the counting answer have $O(r^2+rg)=O(h^8)$ bits, consistent with the general subspace-count bound in that ambient dimension. The integers in the modular decoder have $O(h^2)$ bits. Products, divisions, powers, and modular inverses are therefore polynomial-time bit operations; none of the large integers is treated as a unit-cost object.

To define the postprocessor on arbitrary nonnegative answer strings,
use the direct formula, returning zero on any failed exact division or
negative subtraction. The specified floor division in~\eqref{eq:extract}
always rounds down. This takes polynomial time in the combined input
and answer lengths. The postprocessor uses $h$ and the isolate count of the original input. This first construction gives a metric reduction. Briquel--Koiran's one-answer completeness of independent-set counting composes with this reduction to give metric $\shP$-hardness~\cite{BriquelKoiran}.

\begin{corollary}[Output-only recovery]
The hardness assertion of Theorem~\ref{thm:main} also holds under
the many-one counting convention of Briquel and Koiran.
\end{corollary}
\begin{proof}
Given any graph $G$, join it to a fresh edge. Each of its two new
vertices is adjacent to every original vertex and to the other new vertex.
The resulting graph $G'$ has $h=|V(G)|+2\ge2$ vertices, no isolates,
and exactly $I_G(1)+2$ independent sets. Apply the preceding construction
to $G'$.

The answer $T$ determines $h$. Write $g=h^2+1$ and
$r=r(h)=3g^2+g(g+1)/2+2$. By the digit bound in Lemma~\ref{lem:extract}
and the constant digit $R_0=1$,
\[
 \Pi_r\le T<\Pi_r\,2^{r(g+1)}< \Pi_{r(h+1)}.
\]
Indeed, increasing $g$ by just one increases $r$ by $7g+4$,
and each extra factor in the padding product exceeds $2^r$.
Scan $h=2,3,\ldots$ to the last threshold $\Pi_{r(h)}\le T$.
Return zero if none exists. With $m$ the answer bit length,
$r(h)\ge h$ and $\Pi_{r(h)}>2^h$, so at most $m+1$ thresholds
are tested. Each has polynomially many bits in $m$.
Now use the direct recovery formula with $\iota=0$ and subtract
two, returning zero on invalid arithmetic as above.
All postprocessing thus depends on $T$ alone, in time polynomial in
its bit length. This composes with Definition~2 and Theorem~7(2)
of~\cite{BriquelKoiran}.
If malformed graph strings are assigned count zero, map them to the
fixed six-variable cubic query used above. Its answer is at most
$2^{18}$ by counting ordered triples, below $\Pi_{r(2)}$.
\end{proof}

\subsection{Membership in \texorpdfstring{$\shP$}{\#P}}
For an explicit ANF in $2n$ coordinates, guess an $n\times2n$ binary matrix and accept only canonical reduced row-echelon matrices of rank $n$. Every $n$-space has exactly one such matrix. For each pair of basis rows compute the ANF of the second derivative and check that all coefficients cancel. Translation of a monomial of degree at most three expands into at most eight terms; four translates suffice for a second derivative. Thus the test is polynomial in the explicit input length. Equation~\eqref{eq:diffadd} extends basis-pair vanishing to all direction pairs and all ambient basepoints. The number of accepting witnesses is exactly $\mathsf C_3$. Invalid encodings are rejected. This proves $\mathsf C_3\in\shP$ and completes the hard part of Theorem~\ref{thm:main}.

\section{The quadratic boundary}\label{sec:quadratic}
For a function $F$ of degree at most two, $D_uD_vF$ is the constant alternating polar form $B(u,v)$. Gaussian elimination computes its rank $2s$; let $z=2n-2s$ be the radical dimension.

\begin{proposition}[Classical degenerate symplectic census]\label{prop:quadratic}
For degree at most two,
\begin{equation}\label{eq:quadratic-count}
 \mathsf C_2(F)=
 \sum_{\ell+k=n}\gq z\ell J_s(k)\,2^{k(z-\ell)},
 \qquad
 J_s(k)=\prod_{i=0}^{k-1}\frac{2^{2s-i}-2^i}{2^k-2^i},
\end{equation}
where invalid $\ell$ or $k>s$ contribute zero and empty products are one. This expression is polynomial-time computable in exact bit arithmetic.
\end{proposition}
\begin{proof}
An isotropic $n$-space $U$ meets the radical in an $\ell$-space and projects to a $k=n-\ell$ dimensional isotropic space in the nondegenerate symplectic quotient. There are $\gq z\ell$ choices for the intersection. In the quotient, after choosing $i$ independent isotropic basis vectors, the common perpendicular has dimension $2s-i$ and their existing span has $2^i$ vectors. Thus the numerator of $J_s(k)$ counts ordered isotropic bases; dividing by the number of ordered bases of a $k$-space gives $J_s(k)$. For each intersection and projected space there are $2^{k(z-\ell)}$ quotient graph maps into the radical. These choices are disjoint and exhaustive.

There are $O(n)$ summands, and all factors and counts have polynomial bit length, bounded by the number of $n$-spaces in $\F^{2n}$. Exact arithmetic evaluates the formula in polynomial time. Affine terms of $F$ do not enter its polar form.
\end{proof}
For quadratic bent functions the radical is zero and~\eqref{eq:quadratic-count} becomes $\prod_{i=1}^n(2^i+1)$. This symplectic formula is classical (see also the quadratic count summarized in~\cite[Section~5.1]{Survey2026}); it is included to state the easy side of the complexity transition without leaving its computational model implicit.

\section{Computational checks and scope}\label{sec:limits}
The proofs above are finite algebraic arguments and do not depend on a numerical search. Companion code checks complete small-dimensional derivative spectra against the fiber formula, tests the guard-block classification, and validates the exact decoder on graphs including isolates. These finite checks supplement, rather than replace, the all-size proofs.

Several boundaries deserve emphasis. The all-grade completion transform is valid for arbitrary Boolean $f$, but the stated $\shP$ membership argument uses bounded-degree explicit ANFs. The cubic classification concerns top relaxed spaces, not all lower-dimensional spaces. The one-answer theorem counts ordinary half-dimensional spaces, not the relaxed objects used internally. Bentness is guaranteed by construction rather than tested. The reduction does not preserve approximation ratios. Finally, exact counting hardness is compatible with efficient classification or optimization on special subfamilies and with separately proved extremal count formulas.

\paragraph{Formal verification.}\phantomsection\label{sec:formalboundary}
Lean and the protected Comparator check two finite results: the bijection between accepted certificates and the specified subspaces
(\path{CubicANFWitness.acceptedWiresEquiv}), and the recovery of a nonempty simple graph's independent-set count from one half-dimensional count together with its order and isolate count
(\path{CubicQuerySerialization.graphAnswer_from_half_serialized_count}).
The $\FP/\shP$ classification, bit-complexity analysis, Walsh bentness and exact degree three of the hard instances, and output-only strengthening are written proofs.
Appendix~\ref{app:formal} gives the exact source pins and further Lean coverage.

\section{Further questions}
The natural algorithmic questions include structural restrictions under which the count is tractable, the complexity at a fixed numerical grade, and the extent to which the ambient dimension in a single-query reduction can be reduced. The results here concern exact counting; corresponding approximation problems remain outside their scope.

\paragraph{AI assistance.}
AI systems assisted mathematical exploration, proof engineering, computational checking, and manuscript drafting and revision.

\appendix
\section{Formal verification details}\label{app:formal}
The finite endpoints below were checked with Lean~4.36.0 and pinned Mathlib, with warnings treated as errors. The axiom audit reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The protected Comparator also accepted both endpoints.

\begin{description}[leftmargin=1.4em,style=nextline,itemsep=1pt]
\item[Lean source commit] \path{ad63f78d969bf353cb898bcff2f6d298be5984c0}
\item[Scoped source-projection tree] \path{be9bb6c2c0f71cc53bcd110a9750c778360ccdc3}
\item[Protected Comparator tree] \path{19c336881b875f17fdab0c559e7ea16283c4144b}
\end{description}
These pins identify the audited source and do not indicate registry acceptance.

\begin{description}[leftmargin=1.4em,style=nextline,itemsep=4pt]
\item[Accepted certificates.] \texttt{CubicANFWitness.acceptedWiresEquiv} gives a bijection between accepted bit strings and the specified subspaces. In ambient dimension $N$ and grade $k$, a wire has exactly $2kN$ bits: the canonical row matrix and the one-hot pivot positions. Re-encoding rejects any extra pivot bit. The geometric test evaluates second differences at zero and at each coordinate unit vector. For cubics the mixed difference is affine in the basepoint, so these tests suffice; the direction identity then extends tests on rows to their span. The theorem covers the empty ambient space as well.
\item[One counting answer.] \texttt{graphAnswer\_from\_half\_serialized\_count} recovers the ordinary number of independent sets of any finite nonempty simple graph from the literal padded completion count and the graph's order and isolate count. The formal proof constructs the false-twin relation, proves the guard and isolate counts, extracts the single top digit and then uses a Euclidean residue decoder. It does not assume an oracle-value equation, a packing identity, or the per-grade digit bound. The serialized query is an explicit list of ANF terms with a checked fixed-width address encoding, evaluation identity, and size bound. The graph identity is the metric variant, not the output-only strengthening.
\end{description}

These are finite correctness statements, not theorems about a Turing machine. The Lean statements do not assert Walsh bentness or exact algebraic degree three for the hard instances; both properties are proved by construction in the written argument. Explicit input parsing, the polynomial bit-cost analysis, the complexity-class conclusions, and the stronger output-only recovery are written proofs. The paper's direct-total arithmetic may be used in place of the companion's coefficient-by-coefficient Euclidean arithmetic. On correct oracle answers both return the same independent-set total. The fixed empty-graph branch is a written boundary case, not a hidden premise of the positive-order Lean statement.

For the bit-cost analysis of the checked verifier, $N$ and the number of listed terms are bounded by the explicit input length. There are $k^2(N+1)$ mixed-difference tests and four polynomial evaluations per test. Each evaluation scans the term list with at most three factor lookups per term. Even scanning a linked list of all $2kN$ bits for each lookup, and recomputing a pivot by at most $N$ such lookups, gives a polynomial bound. The pivot table adds no witnesses: it is forced by the reduced row matrix. This accounts for cost over bits, rather than taking row indexing as a unit-cost oracle.

The serial implementation \texttt{wireVerifyGeometrySerial\_exact} returns the same decision as the abstract certificate verifier, and \texttt{scanGeometry\_cost} bounds its witness-wire traversal by $4k^2(N+1)T\cdot12(2kN)$ counted operations for $T$ listed terms. This bound counts cursor steps and witness-cell reads for the geometric scan. It is not a bound for decoding the input, generating addresses, or running a complete Turing machine.
For a typed input with ambient dimension $N$ bounded by input length $L$, \texttt{inputLengthAcceptedEquiv} additionally shows that mandatory zero padding to $2L^2$ bits preserves the exact witness count when $k\leq N$. It does not assume, or prove, a parser for every raw bit string.

For degree two, \texttt{quadraticHalfCompute\_correct} proves that the executable polar-rank and degenerate symplectic census returns exactly the accepted half-grade wire count for a typed quadratic ANF. The accepted-wire bijection identifies that count with the geometric answer on valid inputs. The raw binary parser, integer and tape costs, and their assembly into the degree-two $\mathrm{FP}$ theorem remain written. Small exact replays supplement the formal count, not the bit-complexity proof.

\end{document}